\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Semigroup-graded bar filtrations, R\"omer's conjecture for toric face rings, and matroid 2-sums},
 pdfauthor={Shiwei Chen},
 pdfsubject={Koszul algebras and linear resolutions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\nz}{S^{\circ}}
\newcommand{\one}{\mathbf 1}

\newcommand{\subd}{\mathcal S}
\newcommand{\suppc}{\mathcal M}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Ann}{Ann}

\title[Bar filtrations and Koszul algebras]{Semigroup-graded bar filtrations,
R\"omer's conjecture for toric face rings, and matroid 2-sums}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 20, 2026}

\begin{document}
\begin{abstract}
We filter the normalized bar complex of an associative algebra graded
by a finite semigroup with zero. The associated graded complex is a sum
of tensor products indexed by the successive nonzero products of labels.
This gives a coefficientwise bound on Tor and a criterion for simultaneous
linearity of a family of right ideals. We prove R\"omer's conjecture for
toric face rings over an arbitrary field and obtain linear resolutions
for their cone-incompatibility ideals. Two applications show how much
the choice of grading matters. A quadratic algebra on four generators
realizes the first pole of a projective orbit as its first nonlinear
syzygy. For Ehrhart rings, different ideals on a single cell may use
different regular triangulations, even when they force opposite diagonals.
We also prove that a matroid $2$-sum has a Koszul base ring exactly when
both summands do. A finite certificate excludes recursive lattice
hyperplane splits into cells with regular unimodular flag triangulations
for every matroid with a Fano or dual Fano minor.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In a toric face ring two monomials multiply as in a monoid ring if
their exponents belong to a common cone. Otherwise their product
vanishes. Suppose the ring on each cone is Koszul. How much information
about the zero products suffices to glue the linear resolutions?
R\"omer proposed a condition on the monomial generators. Every set
whose pairs lie in common cones should itself lie in one cone
\cite[Conjecture~5.6]{Nguyen}. Theorem~\ref{thm:romer} proves this
conjecture. The proof also determines a family of ideals with linear
resolutions, one for each cone.

The difficulty already occurs in $k[x,y,z]/(xy)$. Give $x$ and $y$
the two maximal cones as labels and give $z$ their common face.
The natural cut in $[x|z|y]$ comes after $z$, since $xz$ survives
and $xzy$ vanishes. The bar differential has the term $[x|zy]$,
whose cut comes after $x$. A decomposition into subcomplexes indexed
by the cuts would lose this term. There is, however, a decrease from
$(2,1)$ to $(1,2)$ in the sequence of internal degrees between cuts.

Theorem~\ref{thm:run} uses this decrease for associative algebras
with labels in any finite semigroup with zero. The complexes to keep
are the words with nonzero total label, with a condition on the first
letter recording the preceding run. The resulting matrix of homology
series bounds the full bar homology. The bound is sharp in the
diagonal case. For a fan, the condition on the first letter becomes
membership in an ideal. The quadratic condition makes the restriction
of each such ideal to a maximal cone the kernel of a face projection.
This is the only place where the condition enters.

Theorem~\ref{thm:applications} gives two applications. The first
uses a grading for which no merge can cross a cut. It constructs a
flat family with constant local inclusion diagram and a nonconstructible
Koszul locus. The second uses regular subdivisions to change the
multiplication of a domain. The required fine heights are chosen
separately for each ideal of each coarse cell. Sections~\ref{sec:height}
and~\ref{sec:examples} give the criterion and examples separating its
quantifiers. In particular a singular polytope with eight lattice points
passes the test although it has no flag unimodular triangulation.

Theorem~\ref{thm:matroid} concerns two operations on base polytopes.
Matching two colours of generators implements the matroid $2$-sum.
In contrast, an adaptive sequence of lattice hyperplane splits can fail
even if every leaf is allowed an independent order. The obstruction
uses six integral bar calculations on proper subconfigurations.
The Koszulness of the Fano base ring itself remains open here.

All rings and tensor products are over a field $k$ unless indicated
otherwise. All gradings used for homological degrees and internal
weights are ordinary integer gradings. We take $\N$ to contain zero.

\section{A filtration by maximal runs}\label{sec:run}

Let $A=k\oplus A_+$ be a connected, locally finite, nonnegatively
graded associative algebra. Let $S$ be a finite semigroup with
absorbing zero, and put $\nz=S\setminus\{0\}$. A labelling consists
of graded subspaces satisfying
\[
 A_+=\bigoplus_{s\in\nz}V_s,\qquad V_0=0,\qquad V_sV_t\subseteq V_{st}.
\]
The unit has no label. Even when $st\ne0$, the algebra product may
vanish. For $p\in\nz$ define
\[
 J_p=\bigoplus_{s\in\nz,\ ps=0} V_s,\qquad J_*=A_+.
\]
These are right ideals since $ps=0$ implies $p(st)=0$. The extra
symbol $*$ starts a word with no preceding label. Write $p\perp s$
when $p=*$ or $ps=0$.

\subsection{The complexes}
A word $[a_1|\cdots|a_i]$ denotes a tensor of homogeneous letters
$a_j\in V_{s_j}$. Its weight is $n=\sum_j\deg a_j$. For
$p\in\nz\cup\{*\}$ let $G_p$ be the complex of nonempty words with
$p\perp s_1$, in homological degree $i$, with differential
\begin{equation}\label{eq:bar}
 \partial[a_1|\cdots|a_i]
 =\sum_{j=1}^{i-1}(-1)^j
 [a_1|\cdots|a_ja_{j+1}|\cdots|a_i].
\end{equation}
The sign uses the position alone. The right ideal property preserves
the first-letter condition. Every surviving term preserves the total
label. Thus the words of total label $q\in\nz$ form a direct summand
$T_{p,q}$ of $G_p$. The complement of their sum has total label zero.

A complex is \emph{diagonal} if $H_i(-)_n=0$ for $i\ne n$. A right
module $M$ is $d$-linear if $\Tor^A_i(M,k)$ is supported in weight
$i+d$, with the zero module allowed. Koszulness means that $k$ is
$0$-linear. We use the convention that $M(-a)$ raises degrees by $a$.
For $i\ge1$,
\begin{equation}\label{eq:shift}
 H_i(G_p)_n=\Tor^A_{i-1}(J_p,k)_n,\qquad
 H_i(G_*)_n=\Tor^A_i(k,k)_n .
\end{equation}
Indeed the bar resolution has terms $A\otimes A_+^{\otimes j}$,
with the leading action of sign $+1$ and internal signs as in
\eqref{eq:bar}. It is contracted over $k$ by moving the positive
part of the leading coefficient into the first slot, inserting
coefficient $1$, with the unit map in augmented degree. Tensoring
with $J_p$, counting the coefficient as the first letter and negating
the differential gives $G_p$. Tensoring with $k$ gives the unmarked
complex with the empty word adjoined.

For a bigraded complex $K$ write
$\mathcal H(K)=\sum_{i,n}\dim_k H_i(K)_n X^iY^n$.
Set $D_{p,q}=\mathcal H(T_{p,q})$, let $d_p$ be row $p$, and write
$D$ for the square matrix omitting the initial row $*$. The vector
$\one$ is a column of ones.

\begin{theorem}[Semigroup-graded bar filtration]\label{thm:run}
At each positive weight there is a finite filtration of $G_p$ whose
associated graded complex is the part of that weight in
\begin{equation}\label{eq:runs}
 \bigoplus_{\substack{\ell\ge1\\q_1,\ldots,q_\ell\in\nz}}
 T_{p,q_1}\otimes T_{q_1,q_2}\otimes\cdots\otimes T_{q_{\ell-1},q_\ell}.
\end{equation}
In particular
\begin{equation}\label{eq:bound}
 \mathcal H(G_p)\ \le_{\mathrm{coeff}}\ d_p(I-D)^{-1}\one .
\end{equation}
All $T_{p,q}$, including the initial row, are diagonal if and only if
$A$ is Koszul and every $J_p$ for $p\in\nz$ is $1$-linear.
This equivalence persists through any fixed internal weight bound.
Equality holds in \eqref{eq:bound} in the diagonal case, and also
without a linearity assumption if
\begin{equation}\label{eq:nocross}
 rs\ne0,\quad st\ne0\quad\Longrightarrow\quad rst\ne0
 \qquad(r,s,t\in\nz).
\end{equation}
\end{theorem}

\begin{proof}
Read the longest initial block whose label product is nonzero.
Call it a run. Start again at the first excluded letter and repeat.
The positive weights of the runs give a composition
$(n_1,\dots,n_\ell)$ of $n$. Filter increasingly by lexicographic
order on these compositions. The filtration is defined on direct
sums of tensor spaces, independently of bases in the $V_s$.

Consider a surviving merge. Within one run it leaves the product
unchanged, and all prefixes still have nonzero product since the full
run does. A merge of the first two letters of a run preserves the
preceding stop by $qs=0\Rightarrow q(st)=0$. Thus all run weights
stay fixed.

At a boundary let $s,t$ be the final and initial labels on the two
sides. Survival implies $st\ne0$. The preceding run has at least
two letters, for otherwise the stop would give $st=0$. Write its
product as $rs$ with $r$ the product before the last letter. Now
$r(st)=(rs)t=0$. After the merge the preceding run ends immediately
before the merged letter. Its first letter was untouched, so all
earlier cuts stay fixed. Its weight decreases by the positive degree
of the letter labelled $s$. Later cuts may change freely. This proves
the strict lexicographic decrease.

Only merges inside runs remain on the associated graded. Cut a word
into runs and record their labels. Conversely concatenate words in
a summand of \eqref{eq:runs}. Each has nonzero product and the first
letter of the next fails the extension test, so cutting recovers the
tuple. The local differential after $j$ earlier letters carries the
factor $(-1)^j$, exactly the tensor sign. Taking the prescribed
weights in each factor identifies each filtration quotient as claimed.

Over $k$ the homology of each tensor complex is the tensor product
of its homologies. The long exact sequences of successive filtration
levels bound each homology dimension by the sum over the quotients.
The series for $\ell$ factors is $d_p D^{\ell-1}\one$. Positive run
weights make the sum locally finite. This proves \eqref{eq:bound}.
If all factors are diagonal, at weight $n$ the long exact sequences
give short exact sequences in degree $n$ and zero homology elsewhere.
Conversely each $T_{p,q}$ splits off $G_p$ before filtering.
Equation~\eqref{eq:shift} proves the equivalence, also in bounded
weight. Finally \eqref{eq:nocross} rules out the boundary merge just
analysed, so \eqref{eq:runs} then splits the original complex.
\end{proof}

\begin{remark}[Domains]\label{rem:domain}
In a domain a word of nonzero homogeneous letters has nonzero
algebra product. Its total label is therefore nonzero. Every word has
one run, even if the labelling uses arbitrary vector subspaces.
Only a splitting by total label remains in the unmarked complex.
Section~\ref{sec:height} explains how a degeneration can supply
the missing zero products.
\end{remark}

\section{Toric face rings}\label{sec:fan}

\subsection{A retraction calculation}
When the graded pieces are finite dimensional, write the bigraded
Poincar\'e series of a graded right module $M$ over $A$ as
\[
 P^A_M(X,Y)=\sum_{i,n}\dim_k\Tor^A_i(M,k)_n X^iY^n .
\]
The superscript denotes the base ring. We use commutativity for
the relative assertion below.

\begin{lemma}\label{lem:retract}
Let $R\subset S$ be connected commutative graded algebras with a
graded retraction $\pi:S\to R$. Then
\begin{equation}\label{eq:product}
 P^S_k=P^S_R P^R_k.
\end{equation}
In particular $S$ is Koszul exactly when $R$ is Koszul and $R$ is
$0$-linear over $S$. In that case $\ker\pi$ is $1$-linear over $S$.
\end{lemma}

\begin{proof}
We derive the graded product formula using the complexes
of free $R$-modules
\[
 C_j=R\otimes S_+^{\otimes j},\qquad
 L_j=R\otimes R_+^{\otimes j},
\]
with the bar differentials using $\pi$ and the identity, respectively,
for the first action. Thus $H(C)=\Tor^S(R,k)$ and $L$ resolves $k$.
The section gives a chain map $L\to C$. Choose homogeneous cycle
representatives $z(h)$ linearly for $h\in H(C)$. With $H(C)$ given
zero differential, define
\[
 L\otimes_k H(C)\longrightarrow C,\qquad
 v\otimes h\longmapsto v\mathbin{\mathrm{sh}}z(h).
\]
Here the first word is included in $C$, the coefficients in $R$ are
multiplied, and the two words are shuffled with permutation signs.
The shuffle is a chain product. Indeed adjacent mixed merges cancel
in swapped pairs by commutativity. A merge from one word has the
sign of its original position corrected by the intervening letters
of the other word, giving the tensor differential sign. Grouping by
the first letter gives the two leading actions. The map is $R$-linear
and induces the identity under $H(L)\otimes H(C)=k\otimes H(C)$.

A quasi-isomorphism of bounded below complexes of free modules remains
one after tensoring with $k$ over $R$, since its acyclic free cone
splits by induction from the bottom. Applying this to the map above
gives a bigraded vector space isomorphism
$\Tor^S(k,k)\cong\Tor^R(k,k)\otimes_k\Tor^S(R,k)$.
This proves \eqref{eq:product} and also gives the same support
criterion without finiteness assumptions.

The factors have nonnegative coefficients and constant term one.
Hence their product is diagonal exactly when both are diagonal.
Finally $\Tor^S_i(\ker\pi,k)\cong\Tor^S_{i+1}(R,k)$ for $i\ge0$
by the kernel sequence, using $S\otimes_S k\simeq R\otimes_S k$
at the endpoint.
\end{proof}

\begin{remark}[Direction of the retraction]
In \cite[p.~748, Proposition~1.4(b)]{OHH} the two Koszul clauses
are printed with $R$ and $S$ interchanged. The product identity in
the proof gives Lemma~\ref{lem:retract}, as stated also in
\cite[\S3, preprint p.~6]{EN}. For the augmentation retract
$k\subset k[x]/(x^3)=S$, the smaller ring is Koszul but
$\dim_k\Tor^S_2(k,k)_3=1$. Indeed $[x|x^2]$ and $[x^2|x]$ are
cycles with their difference the sole boundary up to scalars.
\end{remark}

\subsection{Joins and restrictions}
Suppose the semigroup is a finite join semilattice, with bottom
$\hat 0$ and a formal top $\infty$ as absorbing zero. No positive
letter is assigned to $\hat 0$. For $C<\infty$ set
\[
 R_C=k\oplus\bigoplus_{s\le C} V_s,\qquad I_{p,C}=J_p\cap R_C .
\]
Projection to $R_C$ splits its inclusion since a join above a label
outside the downset stays outside. In the complex of nonempty words
over $R_C$ starting in $I_{p,C}$, every total label is at most $C$.
Conversely a join bounded by $C$ has all its factors bounded by $C$.
Thus this complex is precisely
\begin{equation}\label{eq:local}
 \bigoplus_{q\le C}T_{p,q}.
\end{equation}
Here $p$ need not lie under $C$.

\begin{corollary}\label{cor:local}
The simultaneous conclusion of Theorem~\ref{thm:run} is equivalent to
Koszulness of $R_C$ and $1$-linearity over $R_C$ of all $I_{p,C}$
for $p\ne *$, for every maximal proper label $C$. For commutative
$A$ it suffices that these $R_C$ be Koszul and each set
\begin{equation}\label{eq:greatest}
 \{s\le C:p\vee s<\infty\}\qquad (p<\infty)
\end{equation}
have a greatest element.
\end{corollary}

\begin{proof}
Every proper label lies below a maximal proper one. Apply
\eqref{eq:shift} and \eqref{eq:local} in both directions. If $F$
is the greatest element in \eqref{eq:greatest}, the set is exactly
the downset of $F$. Thus $I_{p,C}$ is the kernel of the split
projection $R_C\to R_F$. Lemma~\ref{lem:retract} applies.
\end{proof}

\subsection{The quadratic condition}
Let $\Sigma$ be an embedded fan of pointed rational polyhedral cones
in a common lattice space. To each $C$ assign an affine monoid
$M_C\subset C\cap\Z^d$ spanning $C$ as a cone, with
$M_F=M_C\cap F$ on every face $F\le C$. The toric face ring,
denoted $k[\Sigma]$ with the monoids understood, has basis $X^a$
indexed by $\bigcup_C M_C$. Its product is $X^{a+b}$ in a common
cone and zero otherwise. An exponent belonging to a second cone
belongs to its monoid by restriction to the intersection.

Assume a finite homogeneous system of monomial generators of degree
one, with distinct exponents $a_1,\ldots,a_N$. This is the standard
homogeneous setting of \cite[\S2]{Nguyen}. The degrees agree on
overlaps and need not come from a single ambient linear form.
The generators in a cone generate its monoid. In fact, a nonzero
product in that cone can use only points of the cone, by the face
property proved below. In particular each cone is spanned by its
subset of the listed generators and there are finitely many cones.

The \emph{monomial nonface ideal} in $k[x_1,\ldots,x_N]$ is
\[
 \mathfrak a_\Sigma=
 \left(\prod_{i\in I}x_i:
       \{a_i:i\in I\}\text{ is contained in no cone of }\Sigma\right).
\]
It is generated by quadrics, allowing the zero ideal, exactly when
each pairwise compatible set of generators is contained in one cone.
We call this the flag condition, following the equivalence in
\cite[Definition~5.2 and Proposition~5.3]{Nguyen}. Compatibility of
a cone $P$ with a point or a face means joint containment of the
\emph{whole} of $P$ and that point or face in some cone.

\begin{theorem}[R\"omer's conjecture for toric face rings]\label{thm:romer}
In this setting suppose $\mathfrak a_\Sigma$ is generated by quadrics
and $k[M_C]$ is Koszul over $k$ for each maximal cone $C$. Then
$k[\Sigma]$ is Koszul over $k$. For every cone $P$ the ideal
\[
 J_P=\operatorname{span}_k\{X^a:a\text{ is incompatible with }P\}
\]
has a $1$-linear resolution over $k[\Sigma]$. No normality,
unimodularity, purity, shellability or compatibility of term orders
is required.
\end{theorem}

\begin{proof}
Label $X^a$ by its least carrier, the intersection of all cones
containing $a$. The join is the intersection of all common upper
cones, or $\infty$ if there are none. This is associative by the
least upper bound property. The zero cone $\hat 0$ is distinct
from $\infty$. If $a,b$ are in a common cone and a second cone
contains $a+b$, their intersection is a face containing the sum.
A nonnegative supporting form vanishing on the sum vanishes on each
summand. Thus the carrier of a nonzero product is the join and
$R_C=k[M_C]$.

Fix $P$ and a maximal $C$. Collect the generators in $P$ and all
generators in $C$ compatible with $P$. The two groups are internally
compatible and every cross pair is compatible. The flag condition
puts the collection in one cone $D$. Its first group spans $P$,
so $C\cap D$ is compatible with $P$. Every compatible face $E\le C$
is spanned by generators in the second group, hence $E\le C\cap D$.
This also covers $P=\hat 0$. Thus $C\cap D$ is the greatest element
of \eqref{eq:greatest}. Corollary~\ref{cor:local} proves both claims.
\end{proof}

The first assertion answers \cite[Conjecture~5.6]{Nguyen}, which
assumes Koszulness on every cone. The maximal-cone hypothesis
already implies this by face retraction. Conversely Koszulness
descends from the face ring to all its cone rings
\cite[Proposition~5.1]{Nguyen}. A common order as in
\cite[Proposition~5.10(ii)]{Nguyen} would give a different sufficient
condition.

\subsection{Limits of the hypotheses}\label{sec:controls}
The full defining ideal includes binomials. These can make a higher
monomial nonface redundant without making the nonface ideal quadratic.
For instance, in \cite[Examples~2.5 and 5.9]{Nguyen} the maximal
coordinate cones are $12,13,23$, with generators
$2e_1,2e_2,2e_3,e_1+e_2$. The presentation is
\[
 k[x_1,x_2,x_3,x_4]/(x_1x_2-x_4^2,x_3x_4).
\]
The displayed relations have relatively prime leading terms
$x_1x_2,x_3x_4$ in lexicographic order. Nevertheless $123$ is a
minimal nonface. The rows marked by rays $1$ and $2$ have minimal
generators of weight two. The bound \eqref{eq:bound} is strict
even in the initial row, as Table~\ref{tab:fans} shows.

In \cite[Example~5.5]{Nguyen} use generators
\[
 2e_1,\ 2e_2,\ 2e_3,\ e_1+e_2,\ e_2+e_3,\ 2e_4
\]
with maximal cones spanned by generator sets $123,136,26$.
The first monoid uses the first five generators. Its relations reduce
$x_4^2$ to $x_1x_2$ and $x_5^2$ to $x_2x_3$. The parities of the
first and third coordinates determine the residual exponents of
$x_4,x_5$, then all other exponents are determined. Thus these
reductions give a quadratic Gr\"obner basis. The other two rings
are polynomial. The full ideal adds just $x_4x_6,x_5x_6$, since
the extra minimal nonfaces $126,236$ reduce by the binomials.
The integral calculation in Table~\ref{tab:fans} proves
$\dim_k\Tor_3(k,k)_4=1$ over every field. Quadratic generation of
the full ideal alone therefore does not suffice.

Spanning matters for the extra ideals. On the coordinate cones
$12,13,23$ give ray $3$ the zero monoid and use free monoids on the
remaining rays of each cone. The ring is $k[u,v]$ and its generators
satisfy the flag condition. The unused ray is compatible with $u,v$
individually, but $J_3=(uv)$ has no linear generator.

\section{Two applications and a projective orbit}\label{sec:orbit}

The first application uses the equality case \eqref{eq:nocross}.
For the second, write $E(P)$ for the full Ehrhart ring of a lattice
polytope $P$. A subdivision is regular when its maximal cells are
the maximal domains of affinity of a rational convex piecewise affine
function. A triangulation is unimodular if all maximal simplices
have normalized volume one in the full affine lattice. It is flag
if every clique of its edges spans a simplex.

\begin{theorem}[Projective orbits and local heights]\label{thm:applications}
The following assertions hold over any field.
\begin{enumerate}
\item For $f\in\PGL_2(k)$ and $t\in k$ there is a quadratic
associative algebra $A_t$ on four generators, with Hilbert series
$1+4Y+4Y^2$. It is Koszul exactly when the forward orbit of $t$
avoids $\infty$. If $m\ge1$ is the first hit, then
\begin{equation}\label{eq:first}
 \dim_k\Tor^{A_t}_{m+2}(k,k)_{m+3}=1.
\end{equation}
There is no off-diagonal class of smaller homological degree or
smaller weight. Over $\C$ the family can have a nonconstructible
Koszul locus while the maximal local algebras, their intersections
and the inclusion maps stay fixed.
\item Let $\subd$ be a regular lattice subdivision of $P$.
For each face $p$ of $\subd$ and each maximal cell $Q$ suppose there
is a regular unimodular flag triangulation $\Delta_{p,Q}$ of $Q$
with the following property. In every simplex, the vertices that
individually share a coarse cell with $p$ must all lie together
with $p$ in some coarse cell. Then $E(P)$ is Koszul and $P$ has
the integer decomposition property. The triangulations may depend
on both $p$ and $Q$.
\end{enumerate}
\end{theorem}

We prove (i) in this section and (ii) in Section~\ref{sec:height}.
Section~\ref{sec:examples} shows why the order of the quantifiers
in (ii) matters.

\subsection{The multiplication table}
Represent $f$ by an invertible matrix
$H=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
so $f(t)=(at+b)/(ct+d)$. Let $B$ have degree-one basis $x,z,y$,
degree-two basis $P_0,Q_0$, and products
\begin{equation}\label{eq:table}
 xy=P_0,\quad zy=Q_0,\quad zx=dP_0-cQ_0,\quad
 xz=-aP_0,\quad zz=-bP_0 .
\end{equation}
All unspecified products of positive degree vanish. Triple products
vanish, so this defines an associative algebra. Replacing every
quadratic word other than $xy,zy$ by the indicated combination of
these two words decreases the auxiliary weights $2,3,0$ of $x,z,y$.
No word of length three has only these two adjacent pairs. Independence
in the given table shows that the quadratic rules present $B$.

The associated graded for these auxiliary weights is the associative
monomial algebra allowing just $xy,zy$ as pairs. Every quadratic
monomial algebra of this kind is Koszul. Indeed fix the concatenated
word in its reduced bar. Each forbidden pair forces a cut and all
other cuts are optional. The differential deletes one optional cut
at a time. If there is one, insert the first optional cut whenever
absent, with its deletion sign, and use zero when present. This
contracts the complex, since the other deletions cancel in pairs.
If all cuts are forced, the sole word is diagonal. Filtering the bar
by total auxiliary weight now proves Koszulness of $B$, since the
filtration is finite in every internal weight.

Let $W=kP_0+kQ_0$, $v_t=z+tx$, and $M_t=B/v_tB$ as a right module.
Left multiplication by $v_t$ on $B_1$ has matrix
\[
 L_t=\begin{pmatrix}d&-(at+b)&t\\-c&0&1\end{pmatrix}.
\]
The two minors involving the last column are $ct+d$ and $-(at+b)$.
They cannot vanish simultaneously. Thus $v_tB=kv_t+W$. Put
\[
 A_t=B\oplus uM_t,\qquad \deg u=1.
\]
The second summand has square zero, its right action is the module
action, and $B$ acts from the left through the augmentation. These
actions commute. The added relations are
\[
 xu=zu=yu=u^2=0,\qquad u(z+tx)=0 .
\]
They suffice because a surviving word involving $u$ starts with
a single $u$ and continues with a representative in $M_t$.
The basis $1,x,z,y,u,P_0,Q_0,ux,uy$ works over $k[t]$ as well.
Indeed a constant linear combination of the two minors is a nonzero
constant, since $ad-bc\ne0$. This proves flatness and the asserted
Hilbert series.

\subsection{Successive annihilators}
The kernel line of $L_t$ is spanned by
\[
 r_t=(at+b)(x+cy)+(ct+d)z,\qquad
 \Ann_{\mathrm{right}}(v_t)=kr_t+W.
\]
Adding a multiple of $y$ to $v_t$ does not change its action on
$B_+$. If $ct+d\ne0$, multiplication by $r_t$ on $B_+$ is therefore
$(ct+d)$ times multiplication by $v_{f(t)}$. In this case
$r_tB_1=W$ and $r_t$ alone generates the right annihilator.
At a pole, $r_t$ is a nonzero multiple of $x+cy$ and
$r_tB_1=kP_0$. Exactly one further generator, represented by $Q_0$,
is needed in degree two.

In the minimal right $B$-resolution of $M_t$ the first map into
$B$ is left multiplication by $v_t$. The preceding calculation
iterates since it applies also after scaling and adding a multiple
of $y$. If the first hit occurs at $m$, the free terms through step
$m$ are $B(-i)$ for $0\le i\le m$. The kernel at step $m$ has one
minimal generator in each of weights $m+1,m+2$. Thus the first
exceptional class of $\Tor^B(M_t,k)$ has bidegree $(m+1,m+2)$
and multiplicity one. With no hit this constructs an infinite linear
resolution. Minimality forces all later generators at step $i$ to
have weight at least $i$.

\subsection{Counting the marked blocks}
Give $B_+,uM_t$ the labels $e,w$ with $ee=e$, $we=w$ and
$ew=ww=0$. The table is associative and satisfies \eqref{eq:nocross}.
A word has an optional initial $B_+$ block, followed by blocks that
begin with one letter of $uM_t$ and continue in $B_+$. The first
block, including its empty term, computes $\Tor^B(k,k)$. Each
remaining block computes $\Tor^B(M_t,k)$ shifted by one in both
degrees. The tensor decomposition gives
\begin{equation}\label{eq:marker}
 P^{A_t}_k=\frac{P^B_k}{1-XY P^B_{M_t}} .
\end{equation}
At weight $m+3$ an exceptional class must occur in a single marked
block with every other block empty. This proves \eqref{eq:first},
including uniqueness off the diagonal at that weight.

\subsection{A constant diagram}
Take $f(t)=2-1/t$ in characteristic zero. The parameter $1$ is fixed.
The bad finite points are exactly
\[
 t_m=(m-1)/m\quad (m\ge1),
\]
since $f(t_1)=\infty$, $f(t_m)=t_{m-1}$ for $m>1$, and the map
is invertible. Over $\C$ both this set and its complement are
infinite. A constructible subset of the affine line is finite or
cofinite. In particular no fixed finite list of polynomial rank
conditions with Boolean operations decides this Koszul locus.
Late failure of linearity has classical precedents \cite{Roos}.
Here the prescribed projective transformation controls the first
exceptional bidegree.

To keep the local diagram fixed, label $x,y,u$ by the singletons
$X,Y,U$ of a triangle boundary. Assign $z+tx,P_0,Q_0$ to $XY$
and $ux,uy$ to $XU,YU$, respectively. Take union for joins, with
the full triangle absorbing. The products respect these labels,
in particular $u(z+tx)=0$. The three maximal subalgebras are the
same $B$, the algebra on $x,u$ with only $ux$ surviving in degree
two, and its analogue on $y,u$. The intersections and their
inclusions are constant. The projections can vary. This completes
the proof of Theorem~\ref{thm:applications}(i).

This second labelling also illustrates why the simultaneous assertion
in Theorem~\ref{thm:run} matters. For $p=Y$ in the piece $XU$
the local ideal is $k\,ux$. The class $[ux]$ is off the diagonal in
$T_{Y,XU}$ because $[u|x]$ fails the first-letter test. This happens
also at the Koszul point $t=1$. In the unmarked bar,
$\partial[y|u|x]=[y|ux]$ lowers the run composition from $(2,1)$ to
$(1,2)$.

\section{Independent heights for Ehrhart rings}\label{sec:height}

Use the lattice in the affine span of $P$ and its full Ehrhart ring
\[
 E(P)=k[\{(n,m):n\in\N,\ m\in nP\cap\Z^d\}],
 \qquad \deg X^{(n,m)}=n .
\]
The integer decomposition property (IDP) means precisely that $E(P)$
is generated in weight one. We do not assume it in the construction.

For a regular subdivision $\subd$ let $\suppc(x)$ denote the set of
maximal cells containing $x$. For a face $p$ let $\suppc(p)$ consist
of the maximal cells containing it, equivalently those containing
a relative interior point. Include the empty face with full support.
For a maximal cell $Q$ define
\[
 I(p,Q)=
 \operatorname{span}_k\{X^{(n,m)}\in E(Q):n>0,\
       \suppc(p)\cap\suppc(m/n)=\varnothing\}.
\]
This is an ideal since the face containing an interior point of a
segment contains both endpoints.

\begin{proposition}\label{prop:truncated}
Let $r\ge1$. Suppose for each maximal $Q$ the groups
$\Tor_i^{E(Q)}(k,k)$ are diagonal through $i=r$. For each $p,Q$
assume $\Tor_j^{E(Q)}(I(p,Q),k)$ is supported in weight $j+1$
through $j=r-2$, with no condition if $r=1$. Then
$\Tor_i^{E(P)}(k,k)$ is diagonal through $i=r$.
\end{proposition}

\begin{proof}
Homogenize a convex function defining $\subd$ to
$h(n,m)=n h(1,m/n)$ with value zero at the origin. Scale and add a
multiple of the degree to make $h$ nonnegative integral on lattice
points. Being a maximum of finitely many linear forms it is
subadditive. Equality $h(v+w)=h(v)+h(w)$ holds exactly when one
form attains the maximum at both arguments. This means membership
in a common cone over a cell. The multiplicative filtration by
height at most a given value therefore has as associated graded
the face ring of the full cell monoids. This description includes
all lattice points in higher degrees.

Apply \eqref{eq:runs} to its unmarked bar, using cones over faces
as labels. By \eqref{eq:local} the initial factor is a summand of
a local algebra bar. Any later factor of homological degree $i$
uses the module bar for $I(p,Q)$ in degree $i-1$ for some maximal
$Q$ containing its final label. At total homological degree at most
$r$ every later factor has degree at most $r-1$ since the initial
factor is nonempty. The stated hypotheses make all contributing
tensor homologies diagonal. Inequality~\eqref{eq:bound} gives the
conclusion for the face ring. Filtering the original bar of $E(P)$
by the sum of letter heights gives the bar of this face ring on
the associated graded. Finiteness in each weight lifts the vanishing.
\end{proof}

The first two cases describe generators and relations.
Indeed $\Tor_1^A(k,k)=A_+/(A_+)^2$. If $A=T(V)/K$ with $V=A_1$,
then $\Tor_2^A(k,k)=K/(VK+KV)$, by splitting a word at its first
letter in $V\otimes A\to A_+$ and taking minimal generators of the
kernel. In the commutative case the commutators are already quadratic.
Thus for IDP it suffices that the cells have IDP. For IDP and a
quadratic presentation it suffices in addition that the cells have
quadratic presentations and that all $I(p,Q)$ be generated in degree
one.

\subsection{Proof of Theorem~\ref{thm:applications}(ii)}
Fix $p,Q$. Call $v\in Q\cap\Z^d$ allowed if
$\suppc(v)\cap\suppc(p)\ne\varnothing$. For a simplex with vertex
set $U$ the condition reads
\begin{equation}\label{eq:allowed}
 \suppc(p)\ \cap\
 \bigcap_{\substack{v\in U\\v\ \mathrm{allowed}}}\suppc(v)
 \ne\varnothing .
\end{equation}
It suffices to check maximal simplices. The empty intersection over
vertices imposes no restriction.

Use a height inducing $\Delta_{p,Q}$ inside $Q$. Each cone over a
unimodular simplex has free lattice monoid on the homogenized
vertices. Integral barycentric coordinates are unique there and
agree on common faces. Thus all lattice points of $Q$ are vertices
and $\gr E(Q)$ is the Stanley--Reisner ring of the triangulation.
It is Koszul by Theorem~\ref{thm:romer} on the coordinate fan of
the flag complex. The maximal cone algebras are polynomial rings,
which are Koszul by tensoring the one-variable resolutions.

A multiset of vertices supported in a simplex represents a monomial
whose normalized exponent is their average. If this average shares
a coarse cell with $p$, intersection with $Q$ gives a face containing
every contributing vertex. So every such vertex is allowed.
Conversely if all are allowed, \eqref{eq:allowed} supplies a coarse
cell containing the average and $p$. Consequently $\gr I(p,Q)$ is
precisely the ideal generated by the disallowed variables. The
quotient, the ring of the induced subcomplex on the allowed vertices,
is a graded algebra retract. Lemma~\ref{lem:retract} makes the ideal
$1$-linear.

The total-height filtrations on the algebra bar and on
$I(p,Q)\otimes E(Q)_+^{\otimes j}$ have the corresponding bars
of the associated graded objects as their quotients taken together.
Hence $E(Q)$ is Koszul and $I(p,Q)$ is $1$-linear. These conclusions
are intrinsic, so the chosen height can be discarded before the
next pair $p,Q$. Proposition~\ref{prop:truncated} for all $r$
completes the proof. \hfill$\square$

\subsection{The first possible loss on a special fibre}
For comparison there is a converse at the first exceptional weight
when the coarse cells satisfy a flag condition on lattice points.

\begin{proposition}\label{prop:firstloss}
Suppose every set of lattice points of $P$ whose pairs share coarse
cells lies in one coarse cell. Suppose $E(P)$ has diagonal residue
field Tor through homological degree $r$. At the least weight $n$
of any off-diagonal class in a maximal cell ring in degrees at most
$r$, every such class has homological degree $n-1$. Consequently it
suffices to test the cells through weight $r+1$ for diagonal Tor
through degree $r$.
\end{proposition}

\begin{proof}
Fix the total exponent $(n,m)$ of a putative first defect in $Q$.
In the bar of $E(P)$ the minimum possible total height is $h(n,m)$,
attained exactly by words whose letters have a common cell. Every
such word lies in $Q$ since its weighted average belongs to the
common face with $Q$. The minimum subcomplex is therefore the cell
bar at this exponent.

The higher filtration quotients together give the part of the
face-ring bar with at least two runs. The run filtration respects
total exponent and height there, as each run has height determined
by its exponent. In weights below $n$ all local rows are diagonal
through homological degree $r$. Indeed the vertices of $p$ and the
vertices of $Q$ compatible with $p$ give a greatest compatible face
as in Theorem~\ref{thm:romer}. Vertices span their faces even
without IDP. For that face projection, \eqref{eq:product} bounds
relative Tor by absolute Tor in each bidegree, and the kernel shift
in \eqref{eq:shift} cancels the shift from the ideal sequence.

In a tensor product with at least two runs all weights are strictly
below $n$. In total homological degree at most $r+1$ each factor has
degree at most $r$. Hence for $i\le r$ with $i+1<n$ the quotient
by the minimum subcomplex has vanishing $H_{i+1}$, by the two finite
filtrations. Its exact sequence injects the minimum $H_i$ into
$H_i$ of the original bar, which vanishes by hypothesis. As length
cannot exceed weight, only degree $n-1$ remains.
\end{proof}

\section{Examples separating the height conditions}\label{sec:examples}

\subsection{A necessary test using pairs}
In a unimodular triangulation, each sum of two lattice points has a
unique unordered representative supported on an edge or a repeated
vertex. Indeed the midpoint lies in a simplex, and twice its
barycentric coordinates are integral. Uniqueness follows by passing
to the common face of any two simplices containing the midpoint.
For a flag triangulation two distinct triples with the same sum
cannot both have all pairs selected this way. Otherwise the two
supports would span simplices and the same barycentre argument would
give identical triples. If the triangulation is regular, the selected
pair has strictly smaller height sum than each alternative, by a lower
supporting form through the simplex.

For a quadratic Gr\"obner basis in the lattice-point variables the
same uniqueness tests hold. Standard monomials give one representative
of each monoid element, and a triple is standard precisely when
all its pairs are standard. We use the pair and triple tests only
as necessary conditions.

\subsection{Eight lattice points}
In the family of Beck, Delgado, Gubeladze and Micha\l ek
\cite[\S3]{BDGM}, write $W_s$ for the convex hull of the vertical
unit segments over $00,10,01,11$ with lower endpoints at heights
$0,0,0,s$, respectively. The integral shear
$(x,y,z)\mapsto(x,y,z+x+y)$ takes the convex hull $W$ of the
following eight points onto $W_2$.
\[
\begin{array}{c|rrrrrrrr}
 &a&b&c&d&e&f&g&h\\ \hline
 x&0&1&0&1&0&1&1&0\\
 y&0&0&1&1&0&1&0&1\\
 z&0&0&0&0&1&1&-1&-1
\end{array}
\]
Projection to the unit square shows that these are all its lattice
points. Four facets through $e$ have equations $x=0$, $y=0$ and
$z=1\pm(x-y)$, so $W$ is singular.

\begin{proposition}\label{prop:eight}
The ordinary Ehrhart algebra of $W_2$ is Koszul over every field.
There is no flag unimodular triangulation, even without regularity,
and there is no quadratic Gr\"obner basis in its lattice-point
coordinates. The two-cell face ring used below is also Koszul and
has no quadratic Gr\"obner basis in these coordinates.
\end{proposition}

\begin{proof}
Each segment from height $1$ to height $-1$ meets the middle square
$abcd$. Hence $|z|$ induces two cells $abcdef$ and $abcdgh$.
Here and below strings of vertices name convex hulls. The following
heights are in the displayed order for each cell.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Cell & Heights & Maximal lower simplices\\
\midrule
$abcdef$ & $(0,1,1,0,1,0)$ & $abdf,\ abef,\ acdf,\ acef$\\
$abcdgh$ & $(1,0,0,1,0,1)$ & $abcg,\ acgh,\ bcdg,\ cdgh$\\
\bottomrule
\end{tabular}
\end{center}
For the first row the four lower forms are
$x-y,\ x-2y+z,\ y-x,\ y-2x+z$, respectively. Each is strict
at the two omitted points. The second row is the image under
$(x,y,z)\mapsto(x,1-y,-z)$. The determinants of
the edge matrices have absolute value one. The four tetrahedra
cover their cell by volume. Indeed the horizontal section of the
upper cell at $t\in[0,1]$ is $[0,1-t]^2+[0,t](1,1)$, of area
$1-t^2$, giving normalized volume $6\int_0^1(1-t^2)\,dt=4$.
The missing edges are
$bc,de$ in the first row and $ad,bh$ in the second, and the listed
tetrahedra are exactly the maximal cliques. For a marker outside a
cell its allowed vertices in that cell all lie on the common square.
This proves \eqref{eq:allowed}. Theorem~\ref{thm:applications}(ii)
gives the result for the ordinary ring and its proof gives Koszulness
of the face ring as well.

In the ordinary ring the complete list of nonsingleton quadratic
fibres, by adding coordinates, is
\begin{equation}\label{eq:pairs}
 ab=eg,\quad ac=eh,\quad ad=bc,\quad af=de,\quad
 bd=fg,\quad bh=cg,\quad cd=fh .
\end{equation}
Write products here for unordered multisets. If $bc$ and $af$
survive, the triples $bce$ and $a^2f$ have all pairs surviving and
equal sums. If $bc$ and $de$ survive, use $bcf$ and $d^2e$.
Thus $ad$ must survive. The reflection
$(x,y,z)\mapsto(x,1-y,-z)$ interchanges the two cells and forces
$bc$ by the same argument. This contradicts pair uniqueness.
In the face ring the mixed products in $\{e,f\}\times\{g,h\}$
vanish, leaving $ad=bc$, $af=de$, $bh=cg$ as the nontrivial
nonzero fibres. The conflicting triples and their reflections
still lie in single cells, so the same contradiction applies.
\end{proof}

For perspective, at $s=0,1$ the points in column order $00,10,01,11$
and bottom before top admit regular unimodular flag triangulations.
Heights $(0,1,21,24,0,2,42,46)$ and $(0,2,42,45,0,1,21,25)$ give
respectively six and seven maximal simplices, as checked by the
lower supports in the verifier. For $s\ge3$ quadratic moves preserve
the counts in each column. The only possible change would exchange
$00,11$ with $10,01$, whose height intervals $[s,s+2]$ and $[0,2]$
are disjoint. Yet
\[
 (1,1,s)+(s-1)(0,0,0)
 =(1,0,1)+(0,1,1)+(s-2)(0,0,1)
\]
is an equality of $s$-term sums with different counts. Thus the
ordinary degree-one presentation is not quadratic, ruling out
the certificate for every subdivision. For $s\ge4$ the point
$(1,1,3)\in2W_s$ already has no pair decomposition.

\subsection{A sharp failure on smooth triangles}
Write $\Delta_2=\conv(0,e_1,e_2)$. For integers $m,n\ge1$ use
\[
 P_{m,n}=\{(x,y): x,y\ge-m,\ x+y\le n\},
 \qquad h=\max(0,-x,-y).
\]
The three cells $Q,L,R$ correspond to the forms in this order.
The ambient triangle is a translate of $(2m+n)\Delta_2$,
$Q=n\Delta_2$, and
$L=\{-m\le x\le0,\ x\le y\le n-x\}$. Reflection gives $R$.
All four polygons are smooth, as consecutive primitive edge
directions have determinant of absolute value one. The subdivision
has no intermediate coarsening since any two sectors together are
nonconvex at the origin.

\begin{proposition}\label{prop:threshold}
All three cells admit regular unimodular flag triangulations.
For this fixed subdivision the condition of
Theorem~\ref{thm:applications}(ii) holds exactly when $n\ge2$.
For $n=1$ a local incompatibility ideal even needs a quadratic
generator.
\end{proposition}

\begin{proof}
Use the integer grid and the rising diagonal in each whole unit
square. Each polygon cuts a square in a whole square, a half square
or a lower-dimensional face. For $L$ the two slanted boundaries
are separated by at least one vertical unit at $x=0$ and diverge
to the left. The grid subdivision is induced by the piecewise
linear interpolation in each coordinate of $x^2+y^2$ at integers.
Perturbing gives heights $N(x^2+y^2)-xy$ for large $N$ and selects
the stated diagonal. Every clique lies in one unit square, where
flagness and unimodularity follow directly.

At $n=1$ take $p=(-m,-m)$. The points $u=(1,0),v=(0,1)$ of $Q$
are allowed via different cells. The sole simplex in $Q$ contains
both, while the midpoint of $uv$ is disallowed. All vertices of $Q$
are allowed, so $I(p,Q)$ has no linear generator and contains the
product of $u,v$. This obstruction concerns the marked row. The
initial row alone is not decided by that calculation.

For $n\ge2$ a failure inside a cell requires a marker in the two
other cells and a simplex meeting both shared radial sides away
from the origin. Inside $Q$ the only possible lattice pair in a
unit square is $u,v$, excluded by the rising diagonal. In $L$ such
a pair would be $(0,j),(-i,-i)$ with $i,j>0$ and hence differ
vertically by at least two. Reflection handles $R$.
\end{proof}

This gives smooth counterexamples to automatic success on a given
subdivision. The ambient triangles have global regular unimodular
flag triangulations by the grid construction.

\subsection{Two ideals on one square}
For $m\ge1$ let
\[
 B_m=[-m,1+m]\times[-m,1],\qquad
 h=\max(0,-x,-y,x-1).
\]
Denote the cells by $Q,L,R,T$ in this order. These are smooth
polygons. At each endpoint an oblique side of slope $1$ or $-1$
meets an axis-parallel side, or two axis-parallel sides meet.
The central square $Q$ has corners $a=00,b=10,c=01,d=11$.
The bottom cell $R$ has top edge $ab$ and bottom corners
$p=(-m,-m)$ and $q=(1+m,-m)$.

\begin{proposition}\label{prop:box}
For every $m\ge1$ and $d\ge2$ the product subdivision of
$B_m\times[0,1]^{d-2}$ satisfies Theorem~\ref{thm:applications}(ii).
Choosing just one triangulation per maximal cell is impossible
for that test.
\end{proposition}

\begin{proof}
The supports of $p,q$ are $LR,RT$, respectively, where juxtaposition
now lists the containing cells. Their restrictions to $Q$ give
\[
\begin{array}{c|c|c|c}
 \text{marker}&\text{allowed locus}&\text{forbidden pair}&
 \text{required diagonal}\\ \hline
 p&ab\cup ac&bc&ad\\
 q&ab\cup bd&ad&bc
\end{array}
\]
Indeed the midpoint of a forbidden pair is interior to $Q$. The unit
square must use one diagonal. These are the only conflicts there.
For example, with bits $1,2,4,8$ for $Q,L,R,T$, respectively,
the nonempty supports are
$1,2,4,8,3,5,6,7,9,12,13$, read off from the sides and vertices.
Intersecting these supports in the two triangles shows the rising
diagonal fails only at $12$ and the falling one only at $6$.

On each other cell use the grid triangulation above. In $L$ the
shared sides run from $a$ towards $p$ and $c$. Lattice points on
the two sides other than $a$ differ vertically by at least two.
Reflection gives the claim for $T$. In $R$ the shared sides are
$ap,ab,bq$. No unit square meets both outer sides away from their
top endpoints. Each lattice point on $ap$ other than $a$ differs
from $b$ horizontally by at least two, and likewise on the right.
Consequently the allowed vertices of a fine simplex for an outside
marker lie on one shared side belonging to that marker's support.
This verifies \eqref{eq:allowed}.

For one more interval pull back the fine heights and perturb the
upper copy of each vertex by a small multiple of a distinct slope
assigned to its column. Over a base simplex, as the vertical
supporting slope increases, each column changes from bottom to top
in that order. At a change precisely one column doubles. These are
the full lower simplices. They are unimodular by expansion along
the doubled column. The small perturbation preserves the base
subdivision by the finitely many strict support inequalities.
A clique projects to a base simplex. The closed intervals of slopes
selecting its individual vertices intersect pairwise, hence jointly,
so it spans a simplex. Coarse membership ignores the added coordinate,
and \eqref{eq:allowed} lifts. Iterate this construction. Conversely
restriction to the face at a cube corner preserves regularity,
unimodularity and flagness, as well as \eqref{eq:allowed}. The
square obstruction therefore persists in every stated dimension.
\end{proof}

\begin{remark}[Open problems]
Following the formulations recorded in \cite[pp.~1451--1452]{Payne},
the questions left open here for arbitrary smooth lattice polytopes
are IDP (Oda), quadratic generation under normality (Sturmfels), and
normality with Koszulness (B{\o}gvad). Proposition~\ref{prop:eight}
is singular. Propositions~\ref{prop:threshold} and~\ref{prop:box}
concern prescribed subdivisions. None asserts that every smooth
polytope admits a subdivision satisfying \eqref{eq:allowed}.
\end{remark}
\section{Matching colours and matroid sums}\label{sec:match}

For a finite matroid $M$ write $P(M)$ for the convex hull of the
incidence vectors of its bases. Its base ring $k[M]$ is generated
by the monomials with these exponents, homogenized to degree one.
The extra grading coordinate is redundant in positive rank.
A \emph{split tree} of a lattice polytope is a finite rooted binary
tree with that polytope at its root. Each internal node is cut by
an affine hyperplane into two full-dimensional lattice polytopes,
relative to that node. The choice of the next cut may depend on the
child. The leaves must admit regular unimodular flag triangulations,
with independent heights and no agreement required at interfaces.
We allow a tree consisting of just its root.

\begin{theorem}[Matroid $2$-sums and a split obstruction]\label{thm:matroid}
\begin{enumerate}
\item Let $C,D$ be connected commutative $\N^s$-graded Koszul
algebras generated in standard basis degrees, with total weight
$|\alpha|=\sum_i\alpha_i$. Then their matched Segre product
\[
 C\boxtimes D=\bigoplus_{\alpha\in\N^s} C_\alpha\otimes D_\alpha,
 \qquad \deg(C_\alpha\otimes D_\alpha)=|\alpha|,
\]
is Koszul.
\item For finite matroids $M_1,M_2$ with distinguished elements
that are neither loops nor coloops,
\[
 k[M_1\oplus_2 M_2]\text{ is Koszul}
 \quad\Longleftrightarrow\quad
 k[M_1]\text{ and }k[M_2]\text{ are Koszul}.
\]
The same field is used throughout.
\item If $M$ has the Fano matroid $F_7$ or its dual $F_7^*$ as a
minor, $P(M)$ admits no split tree as defined above.
\end{enumerate}
\end{theorem}

Diagonal subalgebras and fixed strands of bigraded Koszul algebras
are treated by Blum \cite{Blum}, who also discusses multigraded
extensions. Kahle and Rauh \cite{KR} distinguish multigraded Segre
products from toric fibre products. We include the homological
argument for the precise simultaneous matching used in (ii).
Shibata \cite[Theorem~3.3]{Shibata} proved preservation under $2$-sums for
quadratic generation and for quadratic Gr\"obner bases.
The argument here requires no choice of presentations.

\subsection{Two degree estimates}
Let $t_i^C(V)$ be the supremum of weights of $\Tor_i^C(V,k)$, with
value $-\infty$ for zero. For an exact augmented complex
$U_\bullet\to V$ we have
\begin{equation}\label{eq:tbound}
 t_i^C(V)\le \max_{0\le p\le i}t_{i-p}^C(U_p).
\end{equation}
Tensor with a free resolution of $k$ and take the two filtrations
of the resulting first-quadrant double complex. One gives Tor for
$V$, the other gives the indicated upper bounds. A module supported
in weights at least $a$ has its $i$th Tor in weights at least $a+i$
by the module bar. If $B$ is a graded retract of a commutative
Koszul algebra $C$, any $a$-linear $B$-module, regarded via the
projection, is $a$-linear over $C$. Indeed apply \eqref{eq:tbound}
to its linear $B$-resolution using Lemma~\ref{lem:retract} for the
$0$-linearity of $B$ over $C$, then use the lower bound.

\begin{lemma}[Fixed count of one colour]\label{lem:strand}
Fix a colour in $C$ and write $M_a$ for the sum of components with
that colour count $a$. Over the retract $B=M_0$, the module $M_a$
is $a$-linear, retaining total weight.
\end{lemma}

\begin{proof}
Choose a minimal multigraded free $C$-resolution $F$ of $k$.
In $F\otimes_C B$ separate the generators according to their shift
$b$ in the chosen colour. Only maps preserving this shift remain,
giving complexes $K_b$ of free $B$-modules. Their $j$th homologies
are summands of $\Tor_j^C(k,B)$ in total weight $j$, by
Lemma~\ref{lem:retract}. Thus they are sums of $k(-j)$ as
$B$-modules. The shift-zero complex $K_0$ resolves $k$ over $B$
by taking the count-zero strand of $F$.

Induct on $a$, starting with $M_0=B$. For $a>0$ the strand of $F$
of count $a$ is exact. Filter it by generator shifts $b\le a$,
increasingly, since the differential can only decrease that shift.
The successive quotients are $M_{a-b}\otimes_B K_b$ with total
shifts retained. For $b>0$ the double complex obtained from a
free $B$-resolution of $M_{a-b}$ and $K_b$ gives
\[
 \Tor_p^B(M_{a-b},H_j(K_b))
 \ \Longrightarrow\ H_{p+j}(M_{a-b}\otimes_B K_b).
\]
Indeed $K_b$ is a nonnegative free complex. The terms on the left
are supported in weight $a-b+p+j$ by induction. Thus in degree
$i+1$ the homology of the quotient by the shift-zero piece has
weights at most $a+i$. By exactness it surjects onto
$H_i(M_a\otimes_B K_0)=\Tor_i^B(M_a,k)$. The lower bound gives
the claim.
\end{proof}

\begin{lemma}[Coordinate truncation]\label{lem:trunc}
For the coordinatewise order the ideal
$C_{\ge\alpha}=\bigoplus_{\mu\ge\alpha}C_\mu$ is
$|\alpha|$-linear over $C$.
\end{lemma}

\begin{proof}
Induct first on the number of colours, then on $|\alpha|$.
With zero shift the module is free, covering also zero colours.
Choose $a=\alpha_i>0$, write $\beta$ for the remaining coordinates
and distinguish colour $i$ as in Lemma~\ref{lem:strand}. There is
an exact sequence
\[
 0\longrightarrow C_{\ge\alpha}\longrightarrow C_{\ge\alpha-e_i}
 \longrightarrow (M_{a-1})_{\ge\beta}\longrightarrow0 .
\]
The final term is acted on through $B$. In its construction take
a minimal multigraded $B$-resolution of $M_{a-1}$. Each summand
at step $j$ has distinguished count $a-1$ and an other-colour shift
$\gamma$ with $|\gamma|=j$. Truncating in the other colours is exact
and replaces that summand by $B_{\ge(\beta-\gamma)_+}$ with the
same shifts. Here positive part is coordinatewise. By the induction
on colours and \eqref{eq:tbound}, the $i'$th Tor of the last term
over $B$ has weights at most
\[
 \max_{j\le i',\,\gamma}
 \{a-1+j+|(\beta-\gamma)_+|+i'-j\}
 \le |\alpha|-1+i'.
\]
Its minimum weight is at least $|\alpha|-1$, so it is linear over
$B$ and hence over $C$. The middle term has the same bound over $C$
by induction on $|\alpha|$. The long exact sequence and the lower
bound for the first term finish the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:matroid}(i)}
Put $R=C\boxtimes D$. Commutativity allows monomial factors to be
matched colour by colour, so $R$ is generated in degree one. Define
\[
 U^D_\alpha=\bigoplus_{\lambda\in\N^s}
 C_\lambda\otimes D_{\alpha+\lambda},\qquad
 U^C_\alpha=\bigoplus_{\lambda\in\N^s}
 C_{\alpha+\lambda}\otimes D_\lambda
\]
in weight $|\lambda|$. Both families are generated in weight zero
by the same matching argument.

In a minimal multigraded $D$-resolution of $D_{\ge\alpha}$ every
shift at step $p$ is $\alpha+\gamma$ with $\gamma\ge0$ and
$|\gamma|=p$. The inequality follows from multidegrees of the
generators and differentials, and the equality from
Lemma~\ref{lem:trunc}. Take components $\alpha+\lambda$, tensor
with $C_\lambda$ and sum over $\lambda$. This exact functor gives
an augmented complex for $U^D_\alpha$. A shift $\alpha+\gamma$
contributes $C_\lambda\otimes D_{\lambda-\gamma}$, hence
$U^C_\gamma(-p)$ on reindexing. At step zero these terms are free
over $R$. Exchange $C,D$ for the other family.

Induction on $i$ simultaneously for both families now gives
$t_i^R(U_\alpha)\le i$ by \eqref{eq:tbound}. For $i>0$ the free
term contributes nothing, and for $p>0$ the inductive bound is
$(i-p)+p$. Both families are $0$-linear. Finally match a linear
$C$-resolution of $k$ with $D$ in equal multidegrees. Its terms
at step $p$ become sums of $U^D_\gamma(-p)$ with $|\gamma|=p$.
Another application of \eqref{eq:tbound} proves Koszulness of $R$.
\hfill$\square$

\subsection{Proof of Theorem~\ref{thm:matroid}(ii)}
Use disjoint ground sets with distinguished elements $e,f$.
The bases of the $2$-sum are unions of two bases containing exactly
one of $e,f$, followed by erasure of those elements. Use two
standard basis colours. Give the first colour to a left basis
containing $e$ and to a right basis omitting $f$, and the second
colour to the others. The two counts are well-defined on monomials.
In degree $m$ the count of $e$ before erasure is recovered from
the left exponent $v$ after erasure as
\[
 m\,\rk(M_1)-\sum_{j\in E(M_1)\setminus\{e\}}v_j .
\]
The count of $f$ is its complement in $m$. Thus erasure is
injective on matched monomials. Conversely any equal colour counts
permit the two lists of bases to be paired. This identifies the
base ring with $k[M_1]\boxtimes k[M_2]$, proving ascent by (i).

The projection sending a matched monomial to its left monomial is
multiplicative and extends linearly. Choose a fixed right basis of
each colour, possible by the assumptions on $f$. Attaching their
product with the prescribed multiplicities defines a graded section
because the counts depend only on the left monomial. The same holds
with the sides exchanged. Descent along the two retractions proves
the converse. \hfill$\square$

\section{An obstruction to recursive splitting}\label{sec:fano}

This section proves Theorem~\ref{thm:matroid}(iii). We use the
known obstruction for an unsplit root, due to Backman, Cheung,
Laso\'n, Liu and Micha\l ek \cite[Theorem~2.8]{Backman} and
independently to De Loera, Ferroni, Morales and Rambau
\cite[Theorem~1.1]{DeLoera}. The proof for a proper first split
is separate. It uses a finite enumeration with explicit integer
certificates. Neither argument decides Koszulness at the root
\cite[Open Problem~6.2]{Backman}.

\subsection{Why a bad child suffices}
A zero-one polytope has no lattice points besides its vertices.
Indeed, each coordinate of a lattice point in the polytope equals
zero or one, forcing that same value in every contributing vertex.
Consequently a lattice split at any node uses only vertices of the
node, and every descendant is again a zero-one polytope.

\begin{lemma}\label{lem:children}
If a split tree exists, every node has IDP and its lattice-point
ring is Koszul and quadratically presented over every field.
\end{lemma}

\begin{proof}
For a leaf use Theorem~\ref{thm:applications}(ii) with the trivial
coarse subdivision. A split by an affine form $\ell$ is regular
by $\max(0,\ell)$, using rational coefficients since the common
facet has a lattice affine basis over $\Q$. For either cell, a
marker inside it gives zero incompatibility ideal. A marker outside
it gives the kernel of the projection to the common facet. The
latter is $1$-linear by Lemma~\ref{lem:retract} once the child is
Koszul. Proposition~\ref{prop:truncated} for all $r$ now works up
the tree. IDP and the quadratic presentation follow from the first
two Tor groups as above.
\end{proof}

\subsection{Enumerating the hyperplanes}
Index the seven nonzero vectors of $\F_2^3$ by their binary integers
$1,\ldots,7$. Let $D=(d_0,\ldots,d_{27})$ consist of the incidence
columns of the lexicographically ordered increasing triples with
nonzero bitwise exclusive-or. These are exactly the bases of $F_7$.
A subset of columns will also be named by its mask
$\sum_{i\in I}2^i$, starting at index zero. The columns have rank
seven over $\Q$, checked by elimination. Their affine span is the
six-dimensional hyperplane $\sum x_i=3$.

Every cut in the tree defines a five-dimensional common lattice
facet, so its plane contains six affinely independent columns.
These are linearly independent because their coordinate sums are
three. Every affine form on the ambient hyperplane is the restriction
of a linear form in seven coordinates. Thus we can use one list of
candidate planes for the entire tree.

For reproducibility, start with the standard basis of the space
of normals. Given an echelon basis $(b_i)$ of a current subspace
and a column $d$, set $f_i=b_i\cdot d$. If some $f_i$ is nonzero,
take the last such index $j$. To intersect with $d^\perp$ remove
$b_j$ and replace the other rows by
\[
 f_j b_i-f_i b_j\qquad(i\ne j).
\]
Divide each row by its content and make its leading entry positive.
The pivot of a changed row is earlier than that of $b_j$, so the
remaining pivots and echelon form are preserved. Starting with the
identity, every pivot column stays zero off its pivot row.
This enumerates the intersections for every choice of independent
constraints, discarding repeated subspaces. At codimensions one
through six the list sizes are
\[
 28,\quad378,\quad2646,\quad8953,\quad11298,\quad3339.
\]
Exactly $3318$ of the last planes have vertices on both sides at
the root. Testing more planes than are valid at a later node is
harmless, since every possible split must be retained until a
necessary test fails.

\subsection{Two necessary tests}
At a node $U\subseteq D$, discard planes with no vertices on one
open side. The two closed children are obtained by omitting the
opposite open side. We next use the following tests.
\begin{enumerate}
\item If $a,b\in U$ form the unique unordered pair with sum $a+b$
in $U$, they cannot be strictly separated. Their midpoint belongs
to a closed child. By IDP there, $a+b$ would have a representation
by a pair in that child, which cannot use both $a,b$.
\item In each closed child, group the multisets of three columns by
their sum. Join two triples of a group when they share a letter.
This is precisely a quadratic replacement of the complementary
pair. If a group is disconnected, the toric ideal is not generated
by quadrics. In fact in that multidegree the differences along
edges span the subspace with coefficient sum zero in each component.
The ideal contains every difference of two triples in the group.
\end{enumerate}

To name the children use the smallest mask under the $168$ elements
of $\GL_3(\F_2)$ acting on the seven points. These permutations are
enumerated by the possible ordered bases. Each is a lattice
isomorphism preserving $D$. The children can be renamed independently
because both must succeed. The multiplicities below count planes
before identification of the resulting pairs. A rejection at the
second test counts the plane only once.

\begin{table}[ht]
\centering
\caption{Candidates at the three nodes that require branching.
A row may display several unordered pairs of surviving children.}
\label{tab:tree}
\small
\begin{tabular}{@{}rrrlr@{}}
\toprule
Node & After (i) & Rejected by (ii) & Surviving pair & Count\\
\midrule
268435455 &84&63&$(1048575,58195967)$&21\\
\addlinespace
1048575 &28&16&$(81907,1007615)$&4\\
        &&&$(259057,524287)$&4\\
        &&&$(259057,1015679)$&4\\
\addlinespace
1007615 &15&9&$(127985,483327)$&2\\
        &&&$(238577,1007487)$&2\\
        &&&$(259057,524239)$&1\\
        &&&$(226161,524095)$&1\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Six integral bar defects}\label{sec:defects}
For $U$ in Table~\ref{tab:defects}, write $jU$ for distinct sums
of $j$ columns, with repetitions allowed, and $0U=\{0\}$.
In exponent $w\in nU$ the length-$i$ bar basis of $k[\N U]$ is
\begin{equation}\label{eq:fiberbar}
 \{(v_1,\ldots,v_i): v_a\in j_aU,\ j_a\ge1,\
                \textstyle\sum_a j_a=n,\ \sum_a v_a=w\}.
\end{equation}
The weight of a letter is determined by its coordinate sum.
Let $s_i$ be the size of this basis and $\rho_i$ the rank of
\eqref{eq:bar} out of it. Put $\rho_1=\rho_{n+1}=0$. For an
independent check let $c(w)$ be the signed Euler characteristic
with the length-$n$ term positive. Separating the first letter gives
\begin{equation}\label{eq:euler}
 c(0)=1,\qquad
 c(w)=\sum_{j=1}^n(-1)^{j+1}
       \sum_{\substack{v\in jU\\w-v\in(n-j)U}}c(w-v)
       \quad(n>0).
\end{equation}
The exponent code is $\sum_{i=1}^7 w_i10^i$. There are no carries
at the indicated weights.

\begin{table}[ht]
\centering
\caption{The six obstructed descendants. The last column names a
row in Table~\ref{tab:boundary}. The top kernel has dimension $b$.}
\label{tab:defects}
\begin{tabular}{@{}rrrrrrrc@{}}
\toprule
Mask & $n$ & Code of $w$ & $c(w)$ & $s_n$ & $\rho_n$ & $b$ & Row\\
\midrule
524287  &5&22220430&27&960&932&28&A\\
1015679 &5&23301330&27&960&932&28&A\\
524239  &5&22220430&27&960&932&28&A\\
483327  &5&22121430&69&1770&1700&70&B\\
524095  &4&11211330&54&312&257&55&C\\
1007487 &4&12301230&9&120&110&10&D\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{All chain dimensions and boundary ranks in the six fibres.}
\label{tab:boundary}
\begin{tabular}{@{}cll@{}}
\toprule
Row & $(s_1,\ldots,s_n)$ & $(\rho_2,\ldots,\rho_n)$\\
\midrule
A & $(1,100,774,1608,960)$ & $(1,99,675,932)$\\
B & $(1,142,1260,2820,1770)$ & $(1,141,1119,1700)$\\
C & $(1,70,327,312)$ & $(1,69,257)$\\
D & $(1,40,150,120)$ & $(1,39,110)$\\
\bottomrule
\end{tabular}
\end{table}

Here is a reproducible integer calculation of the entries. Form the
sets $jU$ by repeated addition and removal of duplicates. Enumerate
\eqref{eq:fiberbar} by trying each weight and each first letter,
recursing only when the remainder belongs to the corresponding sum
set. Each column of the boundary is a signed list of adjacent merges.
Reduce a column at earlier pivot positions in the order in which
they were chosen, by subtracting integer multiples of the stored
columns. If a nonzero column remains, choose an entry of absolute
value one and change sign if necessary. Stop with failure if no such
pivot exists. This procedure succeeds for every matrix in
Table~\ref{tab:boundary}. The pivot minor is a unit and all other
columns reduce to zero, proving both rank inequalities in every
characteristic. In the top map each target word has one weight-two
letter, so its row sign is constant. A second computation using
unsigned rows with unit pivots and a binary rank check gives the
same top rank.

In every case $b=s_n-\rho_n=c(w)+1$, already certifying a defect.
More precisely, $s_i-\rho_i-\rho_{i+1}$ gives one class in degree
$n-1$, $b$ in degree $n$, and zero elsewhere. Thus
\[
 \dim_k\Tor_{n-1}^{k[\N U]}(k,k)_w=1
\]
in all six cases over every field. By Lemma~\ref{lem:children}
none of these masks can occur in a successful tree.

\subsection{Why the two intermediate nodes cannot be leaves}
It remains to exclude stopping at masks $1048575$ and $1007615$.
We give a finite contradiction using strict inequalities between
pair heights. This step needs regularity.

For a mask $U$ use one Boolean variable for each candidate minimum
pair in every nonsingleton pair fibre. Require at least one choice
in each fibre. Singleton pairs, including repetitions, are always
selected. There are two sources of forbidden sets of choices.
\begin{enumerate}
\item For two distinct triples with the same sum, forbid the union
of their required pair choices. This is the triple test of
Section~\ref{sec:examples}.
\item For a choice $ij$ and any other pair $ab$ of that fibre,
record the strict inequality $h_a+h_b-h_i-h_j>0$. If at most five
such left sides sum to the zero form, forbid the set of choices
requesting them.
\end{enumerate}
Both rules are necessary for a regular unimodular flag triangulation.
Ignore a forbidden set with two choices from one fibre, and discard
supersets of smaller forbidden sets. Dropping conditions is safe
for a proof of infeasibility. In fact the final contradiction uses
only the at-least-one clauses and the retained prohibitions.

For (ii) encode a form by its evaluation at $h_i=16^i$. The absolute
value of each coefficient in a sum of at most five forms is at most
five. Repeated reduction modulo $16$ therefore proves that a zero
code is equivalent to a zero form. Match the codes of sums of one
or two forms with the negatives of sums of one, two or three forms,
allowing repetitions. This produces the following counts.
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Mask & Choices & Fibres & Inequalities & Prohibitions & Deductions\\
\midrule
1048575 &98&45&130&3698&548\\
1007615 &66&31&78&892&67\\
\bottomrule
\end{tabular}
\end{center}

The verifier constructs a list of further forbidden sets by branching
on an unfilled fibre and retaining the choices responsible for a
conflict. It then checks the list afresh by reverse unit propagation.
For each proposed forbidden set, assume all its choices selected.
Whenever all but one member of an already forbidden set have been
selected, exclude the last. Whenever only one choice in a fibre
remains, select it. Require either a fully selected forbidden set
or an empty fibre. Each step is forced, so a contradiction proves
the new prohibition. A stalled check fails. The last prohibition
is the empty set in both lists. This makes the proof independent
of the branching heuristic and requires no external solver.

\subsection{Completion of the proof}
A root leaf is excluded by \cite{Backman,DeLoera}. At any proper
root split surviving the two tests, Table~\ref{tab:tree} forces
a child equivalent to $1048575$. It cannot be a leaf. Its splits
force either a mask in Table~\ref{tab:defects} or $1007615$.
The latter cannot be a leaf either, and every surviving split of
it has an obstructed child. This exhausts all possible finite trees
for $F_7$.

The existence of a split tree passes to a lattice face. Intersect
each cut with the face. If both open sides occur the two restricted
pieces are faces of the respective children, so are lattice
polytopes. Otherwise retain a child containing the whole face and
skip that cut. On a leaf the induced triangulation is regular by
restriction, flag since the face subcomplex is induced, and
unimodular in the face lattice since a face of a unimodular simplex
is unimodular there. Deletion and contraction correspond to taking
the minimum or maximum coordinate face and dropping the fixed
coordinate, including the forced values for loops and coloops.
Complementation $x\mapsto\one-x$ is an affine lattice isomorphism
for duality. This proves Theorem~\ref{thm:matroid}(iii).
\hfill$\square$

The six rings are exposed by candidate cuts. They have not been
identified as face retracts of the Fano ring. The proof leaves open
both more general subdivisions and proofs of Koszulness without
triangulated leaves. For example at the full mask the controls
$(n,w_{\rm code})=(4,21122220),(5,22222230)$ give $b=c(w)=695$
and $8977$, respectively. Equality at two exponents has no implication
for all exponents.

\section{Further checks and reproducibility}\label{sec:checks}

\subsection{A separate obstruction for monomial ideals}
A monomial Koszul filtration in the basis variables is a family
of ideals generated by subsets of those variables, containing zero
and the homogeneous maximal ideal, with the following property.
Each nonzero member $I$ can be reduced to a member $J$ by removing
one variable $x$, with $(J:x)$ also in the family.

\begin{proposition}\label{prop:colon}
The Fano ring has no monomial Koszul filtration in its $28$ basis
variables over any field.
\end{proposition}

\begin{proof}
Every member has a $1$-linear resolution. Indeed in
\[
 0\longrightarrow R/(J:x)(-1)\xrightarrow{\ \cdot x\ }R/J
 \longrightarrow R/I\longrightarrow0
\]
induct on Tor degree and within it on the number of variables of
$I$. The middle term uses fewer generators and the left term is
needed one homological degree lower. Starting with degree zero
and the empty ideal, the exact sequence and the lower weight bound
give $0$-linearity of every quotient. Now use the ideal sequence.

In reducing the maximal ideal we must pass from a two-variable
ideal to a singleton. For each ordered pair $a\ne b$ in $D$ put
\[
 C_{a,b}=\{c\in D:c+a-b\in D\}.
\]
These are the degree-one monomials in $(X^b):X^a$, identified
with their exponents. Membership of
$X^v$ in the colon is equivalent to $v+a-b\in\N D$.
For $504$ pairs there is $v\in2D$ with $v+a-b\in2D$ and
$v-c\notin D$ for all $c\in C_{a,b}$. Such a colon needs a
quadratic generator. For instance take $a=124$, $b=135$ and
$v=(1,0,1,0,1,1,2)$.

For the other $252$ pairs the set $C_{a,b}$ has six elements.
Suppose it generates the colon. For $w\in3D$ take vertices
$c\in C_{a,b}$ with $w-c\in2D$. For each $v\in2D$ with $w-v\in D$
make the subset $\{c:v-c\in D\}$ of these vertices a clique.
The verifier finds a disconnected graph for some $w$ in each case.
For $a=124$, $b=125$, take $w=(0,1,1,2,3,1,1)$ with isolated
vertices $235,567$. In multidegree $w$ all the corresponding
generators with their monomial coefficients map to $X^w$, so
the relations form the kernel of the coordinate sum. Multiples
of linear relations span just the edge differences. A disconnected
graph forces a nonlinear first syzygy over every field. Thus the
required colon is never $1$-linear.
\end{proof}

This calculation concerns the specified monomial variables.
Filtrations using arbitrary linear forms are outside its scope.

\subsection{Bar calculations}
The accompanying file \texttt{verify\_certificates.py} uses the Python
standard library. The enumeration and homology calculations in
Section~\ref{sec:fano} and Proposition~\ref{prop:colon} are parts
of the finite proofs. The additional tests below check examples
and identities in bounded ranges. The general results follow from
the arguments in the preceding sections.

For a fan the program records the maximal cones containing each
exponent as a bit mask. A nonzero product has the intersection
mask. The program constructs the words in every internal weight
through four and forms the signed matrices \eqref{eq:bar}. It checks
$\partial^2=0$ and the lexicographic inequalities. Deleting terms
with strict decrease gives the graded differential. Integral unit
pivots as in Section~\ref{sec:defects} give both homology vectors
listed in Table~\ref{tab:fans}, in increasing order of homological
degree. The last column counts strictly decreasing terms in the
unmarked differential at the displayed weight.

\begin{table}[ht]
\centering
\caption{The unmarked bar before and after the run filtration.}
\label{tab:fans}
\small
\begin{tabular}{@{}lrllr@{}}
\toprule
Configuration & $n$ & Original & Graded & Drops\\
\midrule
Nonpure fan &4&$(0,0,0,13)$&$(0,0,0,13)$&0\\
Nonnormal sector &4&$(0,0,0,274)$&$(0,0,0,274)$&276\\
\cite[Examples~2.5, 5.9]{Nguyen} &3&$(0,0,12)$&$(0,2,14)$&10\\
\cite[Example~5.5]{Nguyen} &4&$(0,0,1,92)$&$(0,0,17,108)$&456\\
$W_2$, ordinary &4&$(0,0,0,376)$&$(0,0,0,376)$&0\\
$W_2$, two cells &4&$(0,0,0,376)$&$(0,0,0,376)$&1032\\
\bottomrule
\end{tabular}
\end{table}

The nonpure fan has coordinate facets $12$ and $3$. For the
nonnormal example take the cyclic rays
$(1,0),(1,4),(-1,0),(0,-1)$, with adjacent sectors. In the first
sector use generators $(1,t)$ for $t=0,1,2,4$, and elsewhere just
the bounding generators. The group contains $(1,3)$ and the monoid
contains its double but omits it. The first sector has reductions
$x_1^2\to x_0x_2$ and $x_2^2\to x_0x_4$ decreasing weights
$(0,2,1,0)$. The second coordinate modulo four determines both
binary residual exponents and then the remaining powers are fixed.
The reductions thus give a quadratic Gr\"obner basis. The sector
gradings cannot arise from one ambient linear form, as opposite
rays both have degree one.

As a separate test of \eqref{eq:greatest}, enumerate simplicial
complexes on five named vertices by considering subsets in order
of increasing size and admitting a face only when all immediate
subfaces have been admitted. Among the $6894$ complexes containing
all singletons, precisely $1024$ are flag, and these are exactly
the ones satisfying \eqref{eq:greatest} for every marker and facet.
For a noncommutative check take the two arrows around a directed
two-cycle and kill paths of length three. The four nonzero path
labels give all rows of \eqref{eq:bound} through weight six over
$\Q$ and $\F_5$. The verifier computes the individual summands and
checks the matrix expansion against the leading differential.

\subsection{Further controls}
For \eqref{eq:table} the program checks the kernel transitions for
all $2400$ invertible matrix and finite input pairs over $\F_5$.
It iterates the integer syzygy rule for $t_1,\ldots,t_{128}$ and
the fixed point. Rational bar ranks through weight five at
$1,0,1/2,2/3,5/4$ detect the first two exceptional weights directly.
The cubic consequences of the quadratic presentations have full
rank on all $64$ cubic words in these examples.

The geometric checks enumerate all $2^7$ selections from
\eqref{eq:pairs}, compute the lower supports on both cells, and
check the same local choices after adding the other four points
of $[0,1]^2\times[-1,1]$ at height two. They test the triangles
at $m=1,2,3$ with $n=1$ and at $m=1,2$ with $n=2,3$, and the
boxes at $m=1,2,3$ with one and two added intervals tested at
$m=1$. For the compatibility test the code closes the vertex
supports under nonempty intersections. This includes each face
support even when the relative interior contains no lattice point.

For additional checks on the lower-support routines, the verifier
generates smooth configurations in $\{0,1,2\}^3$ by planar slices
and primitive tangent bases, testing $235$ orbits under box symmetries.
It also groups smooth lattice polygons in $\{0,\ldots,4\}^2$ by
their primitive boundary directions and tests lifts of the resulting
Cayley configurations. These finite examples play no role in the
smooth-polytope questions. For the matched product, the two
projection sections and the inverse to erasure are checked through
degree four for three pairs of matroids, including a summand with
parallel elements. On the full Fano configuration the $105$ sums
with exactly two unordered pair representations supply another
check. Equating the two height sums in each case gives a matrix
of rational rank $21$, leaving just the seven coordinate heights.
No restriction of this kind is imposed on candidate splitting planes.

\end{document}